\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,tikz}
\usetikzlibrary{arrows.meta}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\pifam}{\Pi_{\mathrm{fam}}}
\newcommand{\rev}{\operatorname{rev}}
\newcommand{\sym}{\operatorname{sym}}
\newcommand{\disc}{\operatorname{disc}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\hexid}[1]{\href{https://hexagonmath.org/#1}{hexagon:#1}}
\title{Algebraic directions at one eighth in the uniform\\
Tur\'an spectrum of single $3$-graphs}
\author{Matthew Teschke}
\date{January 3, 2027}
\begin{document}
\maketitle
\begin{abstract}
Which positive real numbers can occur, up to rational scaling, as the gap
between $1/8$ and a smaller positive uniform Tur\'an density?
For a single forbidden $3$-graph the answer is exactly the algebraic
numbers least among their real conjugates. Allowing arbitrary forbidden
families gives the same answer. Each direction occurs along a full
reciprocal progression. In particular every number field in $\R$ occurs
arbitrarily close to $1/8$ from below. Our palettes use two copies of
an ordered block system. We prove that every optimum balances the copies
when each has at least five low colors and the high blocks satisfy
a smallness bound. We also exhibit integral data for which balance fails. Two nearby poles per nonreal
pair suffice to prescribe directions without uniformization. A separate construction
prescribes the field with polynomially many colors in its discriminant for fixed degree.
For every number field $K\subset\R$, each finite derived set below
$4/27$ contains infinitely many points generating extensions of $K$.
A single quadratic point survives all positive finite derivatives.
\end{abstract}

\section{Introduction}
Below the finite-attainment threshold $4/27$, we realize every admissible
direction at $1/8$ using one forbidden $3$-graph per term.
A repeated color in a single allowed triple already gives a palette
value of at least $4/27$. Below this threshold each triple must use
three different colors. This restriction makes it difficult to encode
even a quadratic irrational by the usual block constructions. We show
that the restriction still leaves room for every algebraic direction
permitted by the cubic optimization problem.

For a family $\mathcal F$ of finite $3$-graphs with edges, write
$\pi_u(\mathcal F)$ for the supremum of $p\in[0,1]$ such that for every
$\eta>0$ there are arbitrarily large $\mathcal F$-free $3$-graphs $G$
satisfying
\[
 e(G[U])\ge p\binom{|U|}{3}-\eta |V(G)|^3
 \qquad(U\subseteq V(G)).
\]
Write $\Pi$ for the set of values for singleton families, abbreviated
$\pi_u(F)$, and $\pifam$ for the set allowing arbitrary families.
The real conjugates of a real algebraic number include the number itself.

\begin{theorem}[Directions at one eighth]\label{dir}
Let $\alpha>0$ be real. The following conditions are equivalent.
\begin{enumerate}
\item $\alpha$ is algebraic and least among its real conjugates.
\item There is an integer $L\ge1$ such that for every integer $m\ge1$,
\[
               0<\frac18-\frac{\alpha}{Lm}\in\Pi.
\]
\item For some $r\in\Q_{>0}$ we have $0<1/8-r\alpha\in\pifam$.
\end{enumerate}
Either spectrum can be used in either membership condition.
\end{theorem}

For example, $2-\sqrt2$ occurs, whereas $2+\sqrt2$ is excluded even
for arbitrary families. The scale $L=L(\alpha)$ may depend on the
direction, so this criterion does not decide membership at a given scale.

\begin{corollary}\label{fields}
For every number field $K\subset\R$ and every $\varepsilon>0$ there is
a single finite $3$-graph $F$ with $\Q(\pi_u(F))=K$ and
$0<1/8-\pi_u(F)<\varepsilon$.
\end{corollary}
\begin{proof}
Choose a primitive element $\theta$ of $K$. For rational $a$ sufficiently
close to $\theta$, the identity minimizes $1+(\sigma(\theta)-a)^2$
among real embeddings. Avoid the finitely many midpoints of two
distinct images, including complex ones. Then all images of
$\alpha=1+(\theta-a)^2$ are distinct, so $\Q(\alpha)=K$.
Every term of the progression generates this same field.
\end{proof}

Section~\ref{iteration} iterates a palette construction to obtain
accumulation of every finite order below $4/27$.
Already at $1/8$, a single accumulation point below $4/27$ works simultaneously
for all admissible directions. This answers the first alternative of
Open Problem (iii) in~\cite{block}. Whether every rational limit point
works remains open. The result at $1/2$ in~\cite[Theorem A]{block}
uses finite palette attainment for the obstruction. Here Li and
Liu's theorem supplies attainment throughout the range we need.
For example, $2^{1/d}$ for odd $d\ge3$ and $2-2^{1/d}$ for even
$d\ge2$ give explicit directions of every such degree by Eisenstein's
criterion and inspection of the real roots of $X^d-2$.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}p{.30\linewidth}p{.64\linewidth}@{}}
\toprule
Result & Exact conclusion\\ \midrule
Theorem~\ref{dir} & One family value forces a singleton progression
precisely in the least-real-conjugate directions.\\
Corollary~\ref{fields} & All $K\subset\R$ of finite degree occur below $1/8<4/27$.\\
Example~\ref{small} & $22$ colors give $(626+229z)/5832$ with
$z=(\sqrt{229}-11)/27$.\\
Remark~\ref{broken} & $q=101$, $M_{100}=10$ exclude every symmetric optimum.\\
Theorem~\ref{eff} & $O_d(D^{e_d}+\varepsilon^{-1})$ colors suffice,
$e_d=\min(8-5/d,2d-1+3/d)$, $D=|\disc K|$.\\
Example~\ref{five} & Five colors are optimal for a minimum-closed rainbow palette of irrational value.\\
Theorem~\ref{cb} & $(\sqrt{21}-3)/12$ survives every finite derivative of $\Pi$.\\
\bottomrule
\end{tabular}
\caption{The color bound measures the palette, leaving the order of the forbidden graph uncontrolled.}
\end{table}

\paragraph{Proof roadmap.}
We put two colors of each word on one side and the third on the other.
The third color decides which collisions on the first side cost weight.
A reversal exchanges the sides. Symmetry alone cannot justify setting
the two mass distributions equal. Section~\ref{opt} proves this step by
a quadratic bound on the cost of imbalance. The resulting loss is
the one-variable function from~\cite{block}. For irrational directions
we construct critical points by clustering poles and descend locally to rational
coefficients. Degree one simply takes $c_0=1/100$, bypassing
Theorem~\ref{input}. When only the field matters we can let the critical
values move independently. This freedom removes the analytic deformation
and gives the quantitative result. Section~\ref{nec} proves necessity.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\small,box/.style={draw=blue!50!black,rounded corners=2pt,
fill=blue!4,align=center,inner sep=5pt},arr/.style={-{Stealth},thick,teal!70!black}]
\node[box] (a) at (0,1.6) {Prescribed ratios\\Theorem~\ref{input}, $d\ge2$};
\node[box] (b) at (0,-.1) {Free critical values\\Lemma~\ref{boxes}};
\node[box] (c) at (4,.75) {Rational jets\\Lemma~\ref{jets}};
\node[box] (d) at (7.35,.75) {Balanced optimum\\Lemma~\ref{balance}};
\node[box] (e) at (11,.75) {Single graph\\Proposition~\ref{transfer}};
\draw[arr] (a) -- (c);
\draw[arr] (b) -- (c);
\draw[arr] (c) -- (d);
\draw[arr] (d) -- (e);
\node at (7.35,1.95) (q) {$d=1$};
\draw[arr] (q) -- (d);
\end{tikzpicture}
\caption{Two ways to choose the coefficients. The lower route controls denominators by Lemma~\ref{round}.}
\end{figure}

\section{Reflected palettes and single graphs}
A palette $T$ consists of a finite nonempty color set and a set of ordered
words of length three on it. A $3$-graph is $T$-colorable if some ordering
of its vertices and coloring of its pairs give an allowed word on every
edge $a<b<c$, in pair order $ab,ac,bc$. Write
\[
 \lambda(T)=\max_{p_i\ge0,\ \sum p_i=1}
                 \sum_{(i,j,k)\in T}p_ip_jp_k .
\]
Call a palette rainbow if each word has three distinct letters. A constant
word scores one by itself, and a two-letter word scores $4/27$ by assigning
mass $2/3$ to the repeated letter. A homomorphism maps colors to colors
preserving words. Products test words in each factor. Write $\rev T$ for
word reversal and $\sym T$ for the palette obtained by reordering every
colored triangle in all six ways, using a separate clone of each color
on pairs whose direction is reversed.

\paragraph{Two external transfer theorems.}
Lamaison~\cite[Theorem 1.1]{lam} gives $\pi_u(F)$ as the supremum of
$\lambda(P)$ over palettes $P$ that do not color $F$. Indeed the equal-weight
form gives the same supremum by approximating weights by rationals,
cloning colors in those proportions and projecting to the original palette.
By Kr\'al', Ku\v{c}er\'ak, Lamaison and Tardos~\cite[Theorem 16]{kk},
there exists a finite $F$ colorable by every $P_1,\ldots,P_a$ but
not by $T$ if and only if, for each $i$, the product
$P_i\times\prod_{k\ne i}\sym P_k$ maps to neither $T$ nor $\rev T$.

\begin{lemma}[Reflected list]\label{list}
Let $q\ge1$ be an integer. Start with $q$ low singleton blocks, then
append $M_j\ge1$ high blocks of size $j+1$ for each $j$ in a nonempty
finite set $I\subset\Z_{\ge0}$, with integral counts. Order the blocks
and their contents, keeping the low blocks first. Concatenate two identical
copies $L,R$. For local indices $i<i'$ and arbitrary $k$ include exactly
the words
\[
       (i_L,i'_L,k_R),\qquad (k_L,i'_R,i_R)
\]
for which $k$ is low or $i,i'$ lie in different blocks.
The resulting palette $T$ is rainbow, isomorphic to $\rev T$, and closed
under nonempty coordinatewise minima.
\end{lemma}
\begin{proof}
The strict inequality and the disjoint copies give the rainbow property.
Swapping copies after word reversal exchanges the displayed types.
For a minimum whose middle is left, choose a word attaining this middle.
The minimum first letter is no larger than its first letter, preserving
strict order. If the minimum last letter is high then every last letter
is high, so strict block order also persists. If the minimum middle is
right, all middles are right. In a row attaining this middle the last
letter is smaller, and decreasing it preserves that inequality and also
strict block order whenever the minimum first letter is high.
\end{proof}

\begin{proposition}\label{transfer}
For any rainbow, minimum-closed $T$ isomorphic to $\rev T$, its value on $n$ colors is $\pi_u(F)$ for some single finite
$3$-graph. One can use test palettes on at most $n+1+\binom{n+1}2$ colors.
\end{proposition}
The membership assertion also follows directly from Light's max-closure
criterion~\cite[Lemma 3]{light} by reversing the color order. We give
a direct choice of the bounded tests, using the same closure principle.
\begin{proof}
Let $D_0$ have six directed tags $ab$ for $a\ne b$ in $\{0,1,2\}$ and
words $(ab,ac,bc)$ over the six permutations $abc$. Each column uses every
tag once. Given $P\times D_0\to T$, assign to each color of $P$ the
minimum of its six images. Taking the minimum over the six words proves
$P\to T$. Also $D_0\to\sym P$ whenever $P$ has a word, by coloring
one triangle with that word and using clones on backward tags.

List up to isomorphism all palettes with a word within the stated size
bound which do not map to $T$. The one-color constant word is among them.
Each distinguished product in the second transfer theorem receives
$P_i\times D_0$ by projection and the triangle maps. It therefore cannot
map to $T$ or its isomorphic reversal. Obtain $F$ as above. It has an edge
since $T$ fails to color it, and $\pi_u(F)\ge\lambda(T)$.

Every palette $P$ with $\lambda(P)>\lambda(T)$ receives a listed test.
A word with repetition suffices if present. Otherwise take a maximizing
vector with smallest support. Every pair of support colors occurs in
a word inside the support. Indeed, for an absent pair the objective is
affine along redistribution of their total mass, so one endpoint also
maximizes. If the support has size at most $n$, its restriction is a test.
A map to $T$ would push the weights forward without decreasing the score,
since each target product expands to include all the corresponding source
monomials. For larger support choose $n+1$ colors and retain one witnessing
word per pair, adding at most one further color per pair. Any rainbow
image must separate all the chosen colors, impossible in $T$.
Thus $P$ colors $F$, proving the reverse bound by Lamaison's theorem.
\end{proof}

\section{Why the two sides balance}\label{opt}
Set
\[
 c_j=\frac{(j+1)M_j}{q},\quad C=\sum_{j\in I}c_j,\quad J=\max I,
 \quad S(z)=\sum_{j\in I}\frac{c_j}{1+jz},\quad g=1/S.
\]
The quantity $C$ is the ratio of high to low colors on either side.
Write $u,v=1-u$ for the masses of the left and right sides and $x,y$
for their respective conditional high masses.

\begin{proposition}\label{loss}
For fixed $u,x,y\in[0,1]$ the largest score is
\[
 \frac{uv}{2}\left(1-\frac Hq\right),\qquad
 H=u f(x,y)+v f(y,x),\qquad f(x,y)=(1-x)^2+x^2g(y).
\]
\end{proposition}
\begin{proof}
If a side is empty the score is zero regardless of its conditional
distribution. Otherwise sample two independent left letters and one right
letter. Exactly half the admissible ordered left pairs have the required
order. Equal low letters cost at least $(1-x)^2/q$ in conditional
probability. In a high block of mass $b$ with individual weights $p_i$,
the loss is
\[
 (1-y)\sum p_i^2+yb^2\ge b^2(1+jy)/(j+1).
\]
Uniform weights within blocks and among low colors give equality.
Summing over high blocks and applying Cauchy--Schwarz gives loss at least
$x^2/(qS(y))$, attained with block masses proportional to
$(j+1)/(1+jy)$. This selects an attaining left distribution using only the
total high fraction on the right. At $y=1$ the block loss is independent of the internal split. The corresponding right distribution
can therefore be chosen simultaneously. Adding the contributions with
prefactors $u^2v/2$ and $uv^2/2$ gives the formula.
\end{proof}

\begin{lemma}[Balance]\label{balance}
If $q\ge5$, $CJ\le1/4$, every maximizer satisfies
$u=v=1/2$ and $x=y$. In particular, with $\phi(z)=f(z,z)$,
\[
 \lambda(T)=\frac18-\frac{1}{8q}\min_{0\le z\le1}\phi(z).
\]
For all positive coefficients $\phi$ is strictly convex on $[0,1]$
and has a unique interior minimum in value range $(0,1)$.
\end{lemma}
\begin{proof}
Since $S''=2\sum_j c_j j^2/(1+jz)^3$, Cauchy--Schwarz gives
$2(S')^2\le SS''$, hence $g''\le0$ and $0\le g'\le g'(0)\le J/C$.
Termwise $zS''\le-2S'$, so $zg''\ge-zS''/S^2\ge-2g'$.
Consequently
\[
 \phi''=2+2g+4zg'+z^2g''\ge2(1+1/C).
\]
The positive function $\phi$ starts at $1$ with derivative $-2$ and
ends with positive derivative. Write $b=\min\phi\in(0,1)$.

At a maximum of $K=uv(q-H)$ put $p=uv$, $e=u-1/2$,
$\Delta=x-y$ and $a=CJ$. Equal sides with no high mass give
$K\ge(q-1)/4>0$. Both sides thus have positive mass. Since
$H_x=2u(x-1+xg(y))+vy^2g'(x)>0$ for $x\ge C$, we have $x,y\le C$
by symmetry. Apply Jensen's inequality to $\phi(z)-(1+1/C)z^2$.
Using $vy^2-ux^2=-(x+y)\Delta/2-e(x^2+y^2)$ gives
\begin{align*}
 H-b &=u\phi(x)+v\phi(y)-b+(vy^2-ux^2)(g(x)-g(y))\\
 &\ge [p(1+1/C)-J]\Delta^2-2a|e\Delta|.
\end{align*}
Indeed $|g(x)-g(y)|\le J|\Delta|/C$. Also
$H\ge\min_z((1-z)^2+z^2/C)=h=1/(1+C)$. Thus
$p(q-h)\ge(q-1)/4$, whence
\[
 \tfrac14-p\le\frac{1-h}{4(q-h)}\le\frac{C}{16(1+C)},\qquad
 p(1+1/C)-J\ge\frac{1/4-a}{C}+\frac3{16}.
\]
Comparing with the best diagonal choice yields
\[
 0\ge(q-b)/4-K\ge(q-b)e^2+3p\Delta^2/16-2pa|e\Delta|.
\]
As $3(q-b)/16>pa^2$, the form in $|e|,|\Delta|$ is positive definite.
Thus $e=\Delta=0$.
\end{proof}

At the minimizing $z=x=y<1$, equality in both averaging steps forces
a unique full-support vector. Each low letter has mass $(1-z)/(2q)$,
and each high letter in a block of size $j+1$ has mass
$z/[2qS(z)(1+jz)]$. In the progressions below these masses lie in
$\Q(z)=\Q(\alpha)$ and generate it together since their score does.

\begin{example}[A quadratic field on 22 colors]\label{small}
Take $q=9$ and just $M_1=1$. Then $CJ=2/9$ and the two word types give
$2(11\binom{11}{2}-2)=1206$ words. Here
$\phi(z)=1-2z+(11z^2+9z^3)/2$.
Reducing the score by the stationary equation $27z^2+22z-4=0$ gives
\[
 z=(\sqrt{229}-11)/27,\quad \lambda(T)=(626+229z)/5832,\quad
 \Q(\lambda(T))=\Q(\sqrt{229}).
\]
This is minimal for irrationality under Lemma~\ref{balance} in this
construction. High singletons alone give a rational quadratic minimum.
Otherwise $CJ\ge2/q$ forces $q\ge8$, with at least two high letters
per side. Below 22 colors only $q=8$, $M_1=1$ remains, giving
$12z^2+10z-2=0$ and $z=1/6$.
For comparison the same block at $q=20$ gives the 44-color example
with $C=CJ=1/10$ and field $\Q(\sqrt{181})$.
\end{example}

\begin{remark}[Symmetry breaking]\label{broken}
Take $q=101$ and just $M_{100}=10$, so $c_{100}=10$. Now
$\phi(z)=(1-z)^2+z^2/10+10z^3>9/16$. Up to $1/4$ use the first term
and strictness at equality, and thereafter use the positive increasing
derivative. Yet $(x,y)=(1,0)$ gives $H=1-9u/10$, only $11/20$ at
equal sides. Even this point beats every symmetric point. Moving to
$u=1/2+t$ further increases $uv(q-H)$ by
\[
  9t/40-(q-11/20)t^2-9t^3/10>0\qquad(t=1/1000).
\]
Thus the diagonal reduction can fail with integral block counts.
The example leaves the optimal smallness bounds open.
\end{remark}

\begin{example}[Five colors suffice]\label{five}
The support is $K_5^{(3)}$ minus $\{L_2,b,R_2\}$.
Use the list $\mathcal M_2(P)$ of Section~\ref{iteration} with a
single central color $b$ and no central words. Delete $(L_2,b,R_2)$.
Reversal fixes this word after swapping sides, and no minimum of
remaining words can produce it since only $LBR$ has middle $b$
and both indices would have to be maximal. At total mass $s$ on the missing triple,
averaging within each of the two classes maximizes each pair sum.
The maximum is therefore
\[
 \max_{0\le s\le1}\left(\frac{s^2(1-s)}3+\frac{s(1-s)^2}4\right)
 =\frac{13\sqrt{13}-35}{162},\qquad s=\frac{\sqrt{13}-2}3.
\]
Five colors are necessary for irrationality among minimum-closed rainbow palettes.
Two orders of one support would have a minimum of smaller index sum
on that support, forcing repetition. On four colors the number of
supports thus determines the polynomial up to relabeling. For zero
through four supports the maxima are $0,1/27,1/27,4/81,1/16$,
by merging the two alternatives for a shared pair, averaging the
three leaves of a star, or equalizing all four weights.

Keeping the full list with $P$ the single increasing triple instead
gives seven colors and $23$ words. In Section~\ref{iteration}'s formula
$16F_{2,1/27}=1+3w-9w^2+151w^3/27$. The smaller stationary point
$w=(81-6\sqrt{69})/151$ gives $(1258+69\sqrt{69})/22801$,
beating both endpoints. Both examples lie below $4/27$.
\end{example}

\section{Prescribing a direction}
We first allow arbitrary positive real coefficients in $S$.
A point $t$ is regular here if $t\ne0$, all $1+jt\ne0$ and $S(t)\ne0$.
The estimates in Steps 3--4 of~\cite[Theorem A]{block} already give
the coefficient and index orders needed for balance.
Here we replace the branched-cover argument of~\cite[Theorem A]{block}
by a local construction. A pair of nearby poles can supply any nonreal
critical value, even with the other poles already present.

\begin{theorem}[Elementary two-pole cluster theorem]\label{input}
Suppose $\alpha$ satisfies condition 1 of Theorem~\ref{dir} and has
degree $d\ge2$. List its embeddings $\sigma_i$ with the identity first.
For arbitrarily large integers $h$ there are $2d$ distinct positive
indices $n_j=O_\alpha(h)$ and positive coefficients
$c_{n_j}=O_\alpha(h^{-2})$ for which $\phi$ has $d$ distinct regular
critical points $t_i$ with values $r_0\sigma_i(\alpha)$, $r_0>0$.
The data respect conjugation and $0<t_1<1$.
\end{theorem}
\begin{proof}
Write $\alpha_i=\sigma_i(\alpha)$ and $\tau_i=\alpha_i/\alpha-1$.
We first construct $F(u)=u^2/B(u)$ with
$B(u)=\sum_j A_j/(u-p_j)$, distinct $p_j<0$ and $A_j>0$.
We want simple critical points of values $\tau_i$ for $i>1$,
and use the automatic critical point of value zero at the origin.

Start with $B_0(u)=a/(1+u)$ for $a>0$ so small that
$4/(27a)$ exceeds every real target. These targets are strictly positive.
Thus each has a distinct preimage $p$ in $(-2/3,0)$ under
$F_0=u^2/B_0$, with $F_0'(p)<0$. Allow these centers to vary.
For each nonreal pair take the target $\tau$ in the upper half-plane
and choose a separate fixed center $p<-1$. Use a common parameter
$\delta>0$. At each real center add $\delta^2/(u-p)$ to $B_0$.
At each nonreal target's center add
\[
 \frac{\delta A}{u-p}+\frac{\delta D}{u-p-\delta},
 \qquad A,D>0.
\]
Complete the list to $2d$ poles with $d$ further fixed distinct
negative poles away from all centers and $-1$, of residue $\delta^2$.

At a real center put $u=p+\delta v$. The value and $u$-derivative
of $F$ extend analytically in these coordinates near any $v\ne0$
at $\delta=0$, with limits
\[
 F_0(p),\qquad F_0'(p)+p^2/(v^2 B_0(p)^2).
\]
Choose the positive simple zero in $v$ of the second expression.
At a complex target use the same coordinates but take the derivative
in $v$. The limiting function is
\[
 \frac{p^2}{B_0(p)+H(v)},\qquad H(v)=A/v+D/(v-1).
\]
Writing $x=\sqrt A$, $y=\sqrt D$, we have
\[
 v_*=\frac{x}{x-iy},\qquad H'(v_*)=0,\qquad
 H(v_*)=(x-iy)^2 .
\]
Indeed the numerator of $-H'$ is $A(v-1)^2+Dv^2$,
with two distinct conjugate roots away from $0,1$.
Choose $x-iy$ to be the square root with positive real part of
$p^2/\tau-B_0(p)$, which lies in the lower half-plane.
Then $x,y>0$, the limiting denominator is nonzero and the critical
point is simple. The real determinant of the map from $(x,y)$ to
the real and imaginary parts of $(x-iy)^2$ is $-4(x^2+y^2)$.

The implicit function theorem first continues all these critical
points in local coordinates (a simple complex zero gives an invertible
real derivative). Their values at $\delta=0$ depend on disjoint
parameters. Each real derivative in $p$ is $F_0'(p)\ne0$, and each
complex block is invertible by the determinant above and inversion
away from zero. A second application therefore keeps the values
exactly fixed for small positive $\delta$. Fix such a $\delta$.
All chosen points are distinct, regular away from the origin and
simple, since changing local coordinates now has nonzero slope.
At zero $F''(0)=2/B(0)>0$.

\emph{Integer rounding.}
Write $B=\sum_j a_j/(1+\rho_j u)$ with
$\rho_j=-1/p_j$ and $a_j=A_j\rho_j$. Continue the critical points
$u_i$ under small changes of the parameters for
\[
 G(u)=(1-eu)^2+u^2/B(u).
\]
At $e=0$ impose $d-1$ real constraints (one per remaining real slot and two per nonreal pair)
$G(u_i)-(\alpha_i/\alpha)G(u_1)=0$ for $i>1$, and keep them
imposed as $e,\rho_j$ vary. Indeed the moving points contribute
zero to first derivatives and the origin contributes zero to all
coefficient derivatives. In any $d-1$ coefficient columns the matrix
at the starting data has entries
\[
 -\frac{u_i^2}{B(u_i)^2}\frac{1/\rho_j}{u_i+1/\rho_j}.
\]
After row and column scaling, the Cauchy determinant is the product
of the Vandermondes in $u_i$ and $1/\rho_j$ divided by the product
of all $u_i+1/\rho_j$, hence nonzero. Conjugate rows can equivalently
be replaced by real and imaginary parts. Thus the real implicit
function theorem applies with these coefficients as variables.

Take $e=1/h$ and replace each $\rho_j$ by $n_j/h$ with $n_j$
the nearest integer to $h\rho_j$. For all large $h$ the indices
are positive and distinct and the adjusted coefficients stay positive
and bounded. Since $G'(0)=-2e$ and the second derivative stays
positive near zero, $u_1>0$ and $G(u_1)\to1$. Now
$c_{n_j}=a_j/h^2$ gives $\phi(u/h)=G(u)$, so take $t_i=u_i/h$
and $r_0=G(u_1)/\alpha$. All points are now regular.
\end{proof}

The sign restriction on real targets is intrinsic to this construction.
At a negative real value of $F$ one has $u<0$, $B<0$ and $B'<0$,
so $F'=u(2B-uB')/B^2>0$.

By Theorem~\ref{input}, $C=O_\alpha(h^{-2})$ and $CJ=O_\alpha(h^{-1})$. Choose $h$ so that
$C,CJ<1/10$, more than enough for Lemma~\ref{balance} once $q\ge5$.

\begin{lemma}[Local rational descent]\label{jets}
For a fixed menu $I$ of $2d$ distinct nonnegative indices, the coefficients
are determined continuously near regular data by prescribing the $d$
distinct critical points and their values. For conjugation-compatible perturbations of conjugation-compatible data, strict positivity and strict smallness persist locally. If the points and values are the images of
elements $t,b$ of a degree-$d$ field under all embeddings, the resulting
coefficients are rational.
\end{lemma}
\begin{proof}
At a point $t_i$ of value $b_i$ the two equations are
\[
 S(t_i)=\frac{t_i^2}{b_i-(1-t_i)^2},\qquad
 S'(t_i)=2S(t_i)/t_i+2(t_i-1)S(t_i)^2/t_i^2 .
\]
The first denominator equals $t_i^2/S(t_i)$ initially. These prescriptions
of values and first derivatives are linear in the unknown coefficients
once the first right side is substituted in the second. Put
$P(z)=\prod_{j\in I,\ j>0}(1+jz)$. A homogeneous solution has
$PS$ of degree at most $2d-1$ with $d$ double zeros, hence vanishes.
Evaluation at the poles recovers each nonconstant coefficient, leaving
only the possible constant. Thus the system is invertible, and the solution
varies continuously and is real for conjugation-compatible data.
For field data the $\Q$-linear map from $\Q^{2d}$ to the square of
the field given by $(S(t),S'(t))$ is injective by applying all embeddings
and the same argument. Equal dimensions give surjectivity.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{dir}, sufficiency]
For $d\ge2$ choose $r\in\Q_{>0}$ close to $r_0$ and $t\in\Q(\alpha)$
whose images approximate the $t_i$ simultaneously. Indeed the embedding
matrix of the power basis is Vandermonde and identifies the real
coefficient space with the conjugation-compatible tuples. Rational
vectors are dense there. Apply Lemma~\ref{jets} with $b=r\alpha$.
The identity point remains in $(0,1)$, hence gives the minimum by
Lemma~\ref{balance}. In degree one take only $c_0=1/100$, giving
$\min\phi=100/101=r\alpha$ for rational $r>0$.

Write $r=A/B$ with positive integers $A,B$. Take an integer $Q\ge5$
clearing all $c_j/(j+1)$, and for each $m\ge1$ set
$q=AmQ$, $M_j=qc_j/(j+1)$. The score is
$1/8-\alpha/(8BmQ)>0$ by Lemma~\ref{balance}. Proposition~\ref{transfer}
gives condition 2 with $L=8BQ$. Condition 3 follows by singleton inclusion.
\end{proof}

\begin{example}
For $\alpha=\sqrt[3]{2}$ the companion script \texttt{cluster.py}
uses $h=6000$ and indices $1200,1500,2000,3000,6000,6060$.
The last two come from the cluster at $-1$ with spacing $1/101$
after rounding. Taking the main pole at $-2$ instead of $-1$
is harmless here since no further real value is required.
Rounded iterations only select $t,r$. The script solves the two jet
equations in $\Q[X]/(X^3-2)$, verifies the reconstructed block counts
and both strict bounds, and emits the integers with \verb|--emit|.
The resulting value is $1/8-r\sqrt[3]{2}/(8q)$.
\end{example}

\section{Effective field prescription}
\begin{theorem}\label{eff}
Let $K\subset\R$ have degree $d\ge2$ and absolute discriminant $D$.
There is an integer $Q\ge5$ with
\[
 Q\ll_d D^{e_d},\qquad
 e_d=\min(8-5/d,2d-1+3/d)=
 \begin{cases}9/2&d=2,\\6&d=3,\\8-5/d&d\ge4,\end{cases}
\]
such that for every integer $m\ge1$ a reflected palette on at most
$(11/5)mQ$ colors has value $\lambda$ satisfying
\[
 \Q(\lambda)=K,\qquad 0<1/8-\lambda<1/(8mQ).
\]
In particular $\lambda\in\Pi$, and accuracy $\varepsilon>0$ requires
at most $O_d(D^{e_d}+\varepsilon^{-1})$ colors.
\end{theorem}

Step 1 of~\cite[Theorem C]{block} already fixes the indices
$0,\ldots,2d-1$ by degree alone. We dilate this menu to
$100d\{0,\ldots,2d-1\}$ and choose the dominant coefficient and
pole-splitting signs to keep both $C$ and $CJ$ small for each signature.
The denominator arguments and both discriminant exponents come from
Steps 2--4 of that theorem. We use the interpolation argument of
Lemma~\ref{jets} independently of Theorem~\ref{input}.

\begin{lemma}[Open sets of data]\label{boxes}
Let $d=r+2s$, $r\ge1$, and $E=\R^r\times\C^s$, displaying all $d$
entries by including complex conjugates. Set $h=2d-1$, $H=100d$ and
$I=\{Hk:0\le k\le h\}$. There are effectively selectable closed boxes
with nonempty interiors in $E$ for $t$ and $W$ such that throughout
their product the equations
\begin{equation}\label{eq:jets}
 S(t_i)=t_iW_i,\qquad S'(t_i)=2W_i+2(t_i-1)W_i^2
\end{equation}
give positive coefficients with $C,CJ<1/10$. The $t_i$ are distinct
regular critical points, the values $b_i=(1-t_i)^2+t_i/W_i$ are
distinct, and $t_1,b_1\in(0,1)$.
\end{lemma}
\begin{proof}
Let $\ell=s+1$. Start with $c_{H\ell}=H^{-2}$ and every other
coefficient $\delta^2/H^2$, where $0<h\delta^2<1$. Then
$C<2/H^2$ and $CJ<2h/H<1/10$. In the variable $u=Hz$ we have
\[
 G_\delta(u)=\phi(u/H)=(1-u/H)^2+u^2/B_\delta(u),\qquad
 B_\delta(u)=\frac1{1+\ell u}+\sum_{k\ne\ell}\frac{\delta^2}{1+ku},
\]
where the sum ranges over $0\le k\le h$ with the indicated omission.
At $p=-1/k$ for $k>0$, $k\ne\ell$, we find
\[
 k^2G_0'(p)=3\ell-2k-2k^2/H-2k/H^2.
\]
For $1\le k\le s$ the correction $2k^2/H+2k/H^2$ is less than $k$,
so this is positive. For $2\ell\le k\le h$ it is negative, giving
$2d-2s-2\ge r-1$ available indices.

At $u=p+\delta v$ the term newly introduced at $p$ is $\delta/(kv)$
and its $u$-derivative is $-1/(kv^2)$. Thus $G_\delta'(p+\delta v)$
extends analytically near each nonzero solution at $\delta=0$ of
\[
              G_0'(p)+\frac{p^2}{kB_0(p)^2v^2}=0 .
\]
Both solutions are simple. The implicit function theorem continues them
for small positive $\delta$, preserving real roots and conjugate pairs
by uniqueness. For complex roots the real Jacobian determinant is the
squared modulus of the complex derivative. The limits $p\ne0$,
$B_0(p)\ne0$ and $v\ne0$ guarantee regularity after splitting.
Take both nonreal roots at each positive-sign index and one real root
at each of $r-1$ different negative-sign indices. Divide the resulting
abscissae by $H$ and adjoin as first point the positive minimizer from
Lemma~\ref{balance}. This gives the required $d$ distinct points.

Initially set $W_i=S(t_i)/t_i$. The system~\eqref{eq:jets} is the
same invertible system as in Lemma~\ref{jets}, now with $W_i$ as the
free parameters. All strict inequalities persist on a neighborhood.
With the points fixed, each value varies with derivative $-t_i/W_i^2\ne0$.
Choose the real slots successively to avoid earlier values and the
complex slots to avoid both earlier values and the real axis. Small
closed product boxes inside this open set suffice. For effectiveness
enumerate rational boxes in real coordinates and evaluate determinants
and the displayed formulas by rational interval arithmetic, checking
invertibility and all strict inequalities including separation.
Around any interior solution sufficiently small boxes succeed by
continuity. There are only finitely many signatures for a given degree.
\end{proof}

\begin{lemma}[Rounding and denominators]\label{round}
For the signature of $K$ the boxes of Lemma~\ref{boxes} contain embedding
tuples of $t,W\in K$ giving a common denominator $Q\ge5$ for the
$c_j/(j+1)$ with $Q\ll_d D^{e_d}$.
\end{lemma}
\begin{proof}
Give $E$ the maximum of the absolute values of the coordinates.
For the successive minima $\lambda_i$ of $\mathcal O_K$, Minkowski's
second theorem with covolume $2^{-s}\sqrt D$ gives
\[
 \prod_i\lambda_i\le
 \frac{2^d2^{-s}\sqrt D}{2^r\pi^s}\le\sqrt D .
\]
Products of independent sets of algebraic integers realizing the radii
$\lambda_i,\lambda_{d+1-i}$ span $K$ over $\Q$. Otherwise a nonzero
rational functional $L$ annihilating the products would give orthogonal
spaces of dimension sum $d+1$ for the nondegenerate pairing $L(xy)$.
Nondegeneracy follows since multiplication by nonzero $x$ is bijective.
Thus $\lambda_d\le\lambda_i\lambda_{d+1-i}$, and multiplication over $i$
gives $\lambda_d\le D^{1/d}$.

Rounding in a real basis of $d$ such independent integers costs at most
$dD^{1/d}/2$ in norm. For the smaller of the two box inradii $\rho$,
take $N=1+\lceil dD^{1/d}/(2\rho)\rceil$. Rounding $N$ times the first
center gives $t=T/N$ in its box with $T\in\mathcal O_K$.
The images of $t$ are distinct, so it generates $K$. Write
$F(z)=\prod_i(z-t_i)$ and $\widehat F(X)=N^dF(X/N)\in\Z[X]$, monic.
Put $P(z)=\prod_{j\in I,\ j>0}(1+jz)$ as before. We give two choices
of $W$ and bound a denominator $A_0$ for $R=PS$, of degree at most $h$.

\paragraph{Monic division.}
On real polynomials $L$ of degree below $d$, evaluation
$L\mapsto(F'(t_i)^2L(t_i))_i$ is an isomorphism onto $E$ by separation.
Round the inverse image of the second center coefficientwise into
$M^{-1}\Z$. For $|t_i|\le R_* $ with $R_*\ge1$ the error in the image
is at most $(2R_*)^{2d-2}dR_*^{d-1}/(2M)$, so $M$ can be fixed by
degree. Write $W(z)=F'(z)^2L(z)$, taking $W=W(t)$ in the field, and set
\[
 U=zW+F\bigl(F'L-z(2F''L+F'L')+2(z-1)F'^3L^2\bigr).
\]
At each root of $F$, differentiation of the second term contributes
$W-zW'+2(z-1)W^2$. Hence $U$ has precisely the two jets
in~\eqref{eq:jets}. Therefore $R=(PU)\bmod F^2$ by uniqueness, since
division by $P$ is regular at the nodes.

After $z=X/N$ the exponents of $N$ clearing the following polynomials
are bounded by
\[
\begin{array}{c|ccccccc}
 &F&F'&F''&ML&ML'&z&z-1\\ \hline
 &d&d-1&d-2&d-1&d-2&1&1 .
\end{array}
\]
Thus $MW$ costs $3d-3$, and $M^2U$ at most $6d-4$ from the term
$2(z-1)F F'^3L^2$. Multiplying by $P$ adds $2d-1$. With $A_0=M^2N^{8d-5}$,
division by the monic $\widehat F^2$ gives $A_0R(X/N)\in\Z[X]$.
Substituting $X=Nz$ gives the desired integrality and
$A_0\ll_d D^{8-5/d}$.

\paragraph{Confluent Vandermonde determinant.}
Alternatively round the second center as for the first, giving
$W=G/N$ with $G\in\mathcal O_K$. For $R=\sum_{i=0}^h a_i z^i$ prescribe
\[
 R(t)=P(t)tW,\qquad
 R'(t)=P'(t)tW+P(t)\bigl(2W+2(t-1)W^2\bigr).
\]
The right sides have denominators dividing $N^{h+3}$ in an integral
basis. Use unknowns $a_i/N^i$ and divide the derivative equation by $N$.
The resulting columns are integral coordinates of $(T^i,iT^{i-1})$,
with derivative zero for $i=0$. The right sides now have common
denominator $N^{h+4}$. Applying the embedding matrix to each block
multiplies the absolute determinant by $D$. The transformed determinant
has modulus $\prod_{i<j}|T_i-T_j|^4$ for $T_i=\sigma_i(T)$.
Indeed, use ordinary Vandermonde rows at $T_i,T_i+\eta$, subtract
the first from the second in each pair, divide each difference by
$\eta$ and let $\eta\to0$. As $|T_i|\ll_d N$, the original determinant
has absolute value $0<\Delta\ll_d N^{2d(d-1)}/D$. Cramer's rule clears
$a_i/N^i$, hence $a_i$, with
\[
 A_0=N^{2d+3}\Delta\ll_d D^{2d-1+3/d}.
\]

\paragraph{Returning to the blocks.}
In either construction compare leading coefficients and evaluate at
the poles to get
\[
 c_0=\frac{[z^h]R}{\prod_{j>0}j},\qquad
 c_j=\frac{R(-1/j)}{\prod_{k>0,\ k\ne j}(1-k/j)}\quad(j>0),
\]
with products over the menu. The latter denominator has $h-1$ factors,
so after cancellation at most one extra factor $j$ is needed.
Take $B$ to be the least common multiple of $\prod_{j>0}j$ and all
$(j+1)j\prod_{k>0,\ k\ne j}|j-k|$ for positive $j$ in the menu.
Then $Q=5BA_0$ works. Since $B$ depends only on $d$, choosing the
smaller exponent proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{eff}]
At the identity the interior critical point gives the minimum $b_1$.
The $d$ distinct values are images of $(1-t)^2+t/W\in K$, so
$\Q(b_1)=K$. With $q=mQ$ and $M_j=qc_j/(j+1)$, Lemma~\ref{balance}
gives $\lambda=1/8-b_1/(8mQ)$ on $2q(1+C)\le(11/5)mQ$ colors.
Proposition~\ref{transfer} realizes the value. Taking
$m=\max(1,\lceil1/(8Q\varepsilon)\rceil)$ proves the accuracy bound.
Some dependence on accuracy is unavoidable even for fixed $K$, since
bounded color counts give only finitely many palettes.
\end{proof}

\section{The conjugate obstruction}\label{nec}
\begin{proposition}\label{necessary}
If $b\in\pifam$ and $0<b<4/27$, then $b$ is algebraic and largest
among its real conjugates.
\end{proposition}
\begin{proof}
Li and Liu~\cite[Theorem 1.4(i)]{ll} prove for arbitrary forbidden
families in uniformity $k\ge3$ that every $(k-2)$-uniform density
through $4/k^k$ is a finite palette Lagrangian and a finite-family
value. Strictly below the threshold an optimizing deficient palette
exists for the given family. Taking $k=3$ makes $b$ the maximum of
a rational cubic on a rational simplex.

Nie~\cite[Proposition 2.1]{alg} proves that every such maximum is
algebraic and largest among its real conjugates. We include the
argument to explain why nonreal extensions cause no difficulty.
Choose a smallest face attaining the maximum. In rational affine
coordinates on its span let the polynomial be $f$ and choose an
algebraic maximizer $p$ by real closed field transfer, applying it to
the formula expressing maximality on the face. Then $b=f(p)$ is
algebraic. A vertex gives a rational value, so suppose the face has
positive dimension. The point $p$ is interior relative to the face
and critical. Its negative semidefinite Hessian must be negative
definite. Along a null direction the linear and quadratic coefficients
vanish, and two-sided maximality kills the cubic coefficient. The
resulting constant line reaches a smaller face.

For any other real critical point $w$ on the affine span, even outside
the face, put $g(t)=f(p+t(w-p))$. From $g'(0)=g'(1)=0$ and degree
at most three we get
\[
              g(1)-g(0)=g''(0)/6<0.
\]
Every real extension of the identity of $\Q(b)$ to $\Q(p)$ gives a
critical point of value $b$, hence fixes $p$. There is exactly one such
extension. Nonreal extensions come in pairs, so the relative degree is
odd. Above any real embedding of $\Q(b)$ the same parity now guarantees
a real extension. Its critical value is at most $b$, as required.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{dir}]
In condition 3 the value $b=1/8-r\alpha$ is below $4/27$.
Proposition~\ref{necessary} applies, and the rational affine map
$b\mapsto(1/8-b)/r$ reverses the order on real conjugates.
This gives condition 1 and completes the cycle.
\end{proof}

\begin{corollary}\label{families}
For a spectrum $X$ define
$\mathcal D(X)=\{\alpha>0:\exists r\in\Q_{>0},\ 0<1/8-r\alpha\in X\}$.
Then $\mathcal D(\Pi)=\mathcal D(\pifam)$.
\end{corollary}
\begin{proof}
The inclusion from left to right is immediate. Theorem~\ref{dir}
turns each witness on the right into an entire progression on the left.
\end{proof}

This equality concerns directions. It leaves equality at a specified
scale open. Above the threshold Li and Liu~\cite[Theorem 1.1(iii)]{ll}
give $[4/27,1]\subseteq\pifam$ (allowing the empty forbidden family for $1$), whereas $\Pi$ is countable.
For large $t$, Lin and Zhou~\cite{clique} give $1-1/(t-2)$ for the
complete $3$-graph on $t$ vertices.
Near one, Nie~\cite[Theorem 1.1]{old} (see also
\cite[Theorem 1.9]{comp}) gives every polynomial-time computable real
sufficiently close to one from below in both the ordinary and uniform
single-$3$-graph spectra. The graphs may differ. In particular
$1-(2+\sqrt2)/n$ belongs to both for every sufficiently large integer
$n$. Its direction at one has a smaller real conjugate $2-\sqrt2$.
Thus the analogous conjugate obstruction fails there.

\section{Iterated accumulation below the threshold}\label{iteration}
Write $S'$ for the accumulation points of $S$ in $\R$, put
$S^{(0)}=S$, $S^{(r+1)}=(S^{(r)})'$ and take
$S^{(\omega)}=\bigcap_{r\ge1}S^{(r)}$, equivalently the $\omega$-th
derivative of the closure. We make no attainment claim at the limit stage.
Li and Liu~\cite[Section 10.1]{ll} already give density on
$[5/96,4/27)$ for finite families. For single graphs
Light~\cite[Theorem 1]{light} gives a strictly decreasing sequence.

\begin{theorem}\label{cb}
For every number field $K\subset\R$ and integer $r\ge0$ there are
infinitely many algebraic $y\in\Pi^{(r)}\cap(0,4/27)$ with
$K\subseteq\Q(y)$ and $[\Q(y):K]\mid 2^r$.
In particular each finite derivative contains points of unbounded degree there. Moreover
\[
  \mu_*=\frac{\sqrt{21}-3}{12}\in\Pi^{(\omega)}\cap(0,4/27).
\]
\end{theorem}
\begin{proof}
Let $S$ consist of the values of rainbow, minimum-closed palettes
isomorphic to their reversals. Proposition~\ref{transfer} gives
$S\subseteq\Pi$. Given such a palette $P$ of value $\mu$, put two
ordered sets $L,R$ of $q\ge2$ colors \emph{before} its colors $B$,
in order $L<R<B$. Keep $P$ and add all words of types
\[
 LLB,\ LLR,\ LBR,\ LRR,\ BRR,
\]
requiring increasing indices in $LL$ and decreasing indices in $RR$.
This defines $\mathcal M_q(P)$. Swapping corresponding outer colors
and applying the reversal isomorphism on $B$ reverses the list.
All words are rainbow. Taking the minimum of an added word with a word of $P$ changes at most
a possible $B$ letter of an added word. Among added words a left
middle forces a left first letter with smaller index, by the row
attaining the middle. Otherwise a right middle forces a smaller right
last letter by the same argument. A middle in $B$ leaves only $LBR$.
Thus minimum closure persists.

At masses $u,v,w$ on $L,R,B$, equal weights within each outer set
maximize its pair sum, giving $au^2,av^2$ for $a=(q-1)/(2q)$.
Optimizing also inside $B$ gives
\[
 \mu w^3+a[u^2(v+w)+v^2(u+w)]+uvw
 =F_{q,\mu}(w)-\tfrac14(u-v)^2[a(1-w)+(1-2a)w],
\quad
\]
\[
 F_{q,\mu}(w)=\mu w^3+\tfrac14(1-w)^2[a+(1+a)w].
\]
Hence every optimum balances the sides. The maxima $\Phi_q(\mu)$
on $[0,1]$ are continuous and nondecreasing in $\mu$. As $q$ grows,
uniform convergence of the cubics gives the limiting maximum
$\Phi(\mu)$ with $a=1/2$. Indeed the difference of the cubics is
$(1-w)^2(1+w)/(8q)$, so $0\le\Phi(\mu)-\Phi_q(\mu)\le1/(8q)$.

On $I=[0,\mu_*]$ the limiting derivative in $w$, multiplied by eight, is
$1-10w+(9+24\mu)w^2$. Its smaller root and corresponding value are
\[
 t=(5+\sqrt{16-24\mu})^{-1},\qquad
 H(t)=(3+2t-5t^2)/24.
\]
Here $1/9\le t\le(\sqrt{21}-4)/5<1/8$. Substitution gives
$H(t(\mu_*))=\mu_*<4/27$. Since $H$ increases on this range and
$dH(t(\mu))/d\mu=t^3\le1/512$, the local maximum dominates the
endpoint $\mu$ at one, strictly below the fixed point. It beats the
other endpoint by the initial positive slope. Thus $\Phi=H\circ t$
is a strictly increasing contraction of $I$ into itself.

For $\mu<\mu_*$ in $I$, eventually $\Phi_q(\mu)>\mu$.
For such $q$ each maximizer has $w<1$, so increasing $q$ strictly
raises the maximum. In contrast, for \emph{every} $q\ge2$ and $\mu\in I$,
the initial slope $F'_{q,\mu}(0)=(1-a)/4>0$ forces every maximizer to
have $w>0$. Evaluating at the same $w$ for a larger input $\nu\in I$
raises the score by $(\nu-\mu)w^3>0$. Thus each $\Phi_q$ is strictly
increasing on $I$.
To see that $\Phi$ raises derivative order, set $A_0=S\cap[0,\mu_*)$
and $A_{r+1}=A_r'\cap[0,\mu_*)$. Monotonicity of taking accumulation points gives $A_r\subseteq\Pi^{(r)}$ by induction.
Each $\Phi_q$ preserves $A_0$
since $\Phi_q\le\Phi$. For $r\ge1$, approximate a point of $A_r$ by distinct points of
$A_{r-1}$. Their images remain distinct and converge to its image.
Thus by induction each $\Phi_q$ preserves every $A_r$.
Hence $\Phi(A_r)\subseteq A_{r+1}$ by varying $q$.
Starting at the empty word list on one color, the strictly increasing
iterates of zero converge to $\mu_*$. For each $r\ge1$ the tail from
step $r$ lies in the closed set $\Pi^{(r)}$ since positive derivatives
are nested. This proves the limit assertion.

Now suppose $\mu\in I$ is algebraic and largest among its real conjugates.
Write $t=t(\mu)$, $y=H(t)$ and $R(t)=(10t-1-9t^2)/(24t^2)=\mu$.
If $t<s\le2/5-t$, then
\[
 R(s)-R(t)=\frac{(s-t)(s+t-10st)}{24s^2t^2}>0,
\]
since $10st<(5/2)(s+t)^2\le s+t$. If $t$ had degree two over
$\Q(y)$, its other image under $H(X)=y$ would be $2/5-t>t$,
giving a larger real conjugate of $\mu$. Thus
$\Q(y)=\Q(t)\supseteq\Q(\mu)$, with relative degree at most two
by the equation for $R$. Every real image of $y$ now comes from a
real image $s$ of $t$. Since $H(s)>H(t)$ requires $t<s<2/5-t$,
the same argument shows that $y$ too is largest among its real conjugates.

Corollary~\ref{fields} supplies infinitely many distinct seeds in $A_0$
generating $K$, all below $1/8$. Proposition~\ref{necessary} gives the
conjugate property at the start. Iterating $\Phi$ preserves distinctness
by strict monotonicity, and the tower law gives the asserted divisibility.
\end{proof}

The rational progression of Theorem~\ref{dir} gives $1/8\in A_1$
in the proof above. Thus $\Phi(1/8)=(181+13\sqrt{13})/1728$ is in $\Pi^{(2)}\subseteq\Pi'$, and
$\Phi(32/243)\in\Pi^{(2)}$ generates $\Q(\sqrt{65})$, since
$\Phi(0)=32/243$ and the radical in $t$ becomes $4\sqrt{65}/9$.
Indeed the two conjugate values of $t$ have sum $10/(9+24\mu)$,
different from $2/5$ here, so $H$ separates them.

\section{Certificates and replay}
The Lean~4 formalization, exact-arithmetic checks, and replay instructions are publicly available at
\href{https://github.com/Tchotchke/math-companions/tree/main/algebraic-directions-one-eighth}{\texttt{github.com/Tchotchke/math-companions}}
(directory \texttt{algebraic-directions-one-eighth}). Lean replay requires built Mathlib
v4.37.1 packages.

\paragraph{Exact companion.}
Running \texttt{./verify.sh} with Python 3.10 or later checks the
finite examples, relabelings, symmetry margins and negative controls
using integers and rational arithmetic. In particular \texttt{cluster.py}
checks the two-pole identities and \texttt{embed.py} checks reflected
embeddings and their limiting cubic. Both denominator constructions
are tested modulo $X^2-2$, $X^3+X^2-2X-1$ and $X^3-2$. In the last
case rational pairs approximate a nonreal split near $u=-1$.
The checks certify both interpolation equations exactly in the field,
positivity, both smallness inequalities, integral counts and a
nonrational value, which suffices in prime degree. Adding $10^{-60}$
to the remainder preserves the coarse bounds but violates the value
equation. These finite checks illustrate the proofs and do not certify
the general existence statements or the external inputs.

\paragraph{Lean certificate.}
The companion's \texttt{verify\_lean.sh} compiles all 13 modules with
Lean 4.37.1 and \texttt{-DwarningAsError=true}, replays them with
\texttt{leanchecker} and checks the axioms of all 500 public theorems
(including generated declarations). The only axioms used are
\texttt{Classical.choice}, \texttt{Quot.sound} and \texttt{propext}.
The sources contain no \texttt{sorry}, \texttt{admit}, custom
\texttt{axiom} or \texttt{native\_decide}.
\begin{center}
\small
\begin{tabular}{@{}lrl@{}}
\toprule
Module & Theorems & Corresponding argument\\
\midrule
\texttt{Palette} & 43 & Reflected lists and closure (\S2)\\
\texttt{Obstruction} & 17 & Bounded obstructions and products (\S2)\\
\texttt{Family} & 6 & Finite test family (\S2)\\
\texttt{Reduction} & 34 & Reduction of the word score (\S3)\\
\texttt{Symmetry} & 53 & Balance under the stronger hypotheses (\S3)\\
\texttt{Optimization} & 20 & Optimum under the stronger hypotheses (\S3)\\
\texttt{Witness44} & 17 & Quadratic field on 44 colors (\S3)\\
\texttt{Examples} & 9 & Asymmetry and block size bounds (\S3)\\
\texttt{Witness5} & 81 & Five colors and minimality (\S3)\\
\texttt{Cluster} & 85 & Two-pole identities and cubic example (\S4)\\
\texttt{EffectiveAlg} & 12 & Polynomial reduction and denominators (\S5)\\
\texttt{Hermite} & 19 & Hermite interpolation (\S5)\\
\texttt{Embed} & 104 & One embedding and its limiting map (\S7)\\
\midrule
Total & 500 &\\
\bottomrule
\end{tabular}
\end{center}
The following distinctions specify where the manuscript supplies
arguments beyond these certificates.

\paragraph{Balance and witnesses.}
The Lean balance and optimization results use $C,CJ\le1/10$ and
$q\ge5$. They cover the 44-color comparison. The strengthened
Lemma~\ref{balance}, full-support conclusion and 22-color minimality
argument are manuscript proofs. The companion checks the 22-color
example by exact arithmetic.

\paragraph{External literature theorems not formalized in Lean.}
Lamaison~\cite[Thm.~1.1]{lam},
Kr\'al'--Ku\v{c}er\'ak--Lamaison--Tardos~\cite[Thm.~16]{kk},
Li--Liu~\cite[Thm.~1.4(i)]{ll}, and Nie~\cite[Prop.~2.1]{alg}
(Section~6) remain external inputs.
\texttt{Family.lean} certifies the finite test family and product
exclusion, and \texttt{Embed.explicit\_second\_derivative} is explicitly
parameterized by $\texttt{transfer} : \texttt{paletteValues}\subseteq S$.

\paragraph{Analytic continuation and asymptotic existence in
Theorem~\ref{input} (\texttt{Cluster.lean}).}
Lean certifies the algebraic/analytic derivative, sign-obstruction,
real-Jacobian, and Cauchy/real-paired determinant identities plus the
exact $\Q[X]/(X^3-2)$ Hermite certificate for Example~4.3 ($\sqrt[3]{2}$).
The two IFT continuation steps, general asymptotic existence for
arbitrary admissible $\alpha$, and instantiation of a 1134-digit
\texttt{Blocks} type remain manuscript proofs.

\paragraph{Embedding and iteration (Section~7).}
In \texttt{Embed.lean}, \texttt{cubic\_uniform\_bound} bounds the
cubic error by $1/(8q)$, \texttt{cubic\_uniform\_limit} gives uniform
convergence in $w$ for fixed $\mu$, and \texttt{Phi\_q\_tendsto}
gives pointwise convergence of maxima in $\mu$. The uniform estimate
for maxima follows on paper. Lean also covers single-step closure,
balance, strict monotonicity, contraction and the fixed point,
odd-degree divisibility and single-step derived-set arguments.
The theorem \texttt{explicit\_second\_derivative} assumes both transfer
and $1/8\in\texttt{derivedSet}(\texttt{paletteValues})$.
The induction through all finite derivatives, convergence of the iterates
to $\mu_*\in\Pi^{(\omega)}$, seed construction and propagation of
subfields by real conjugates are manuscript arguments.

\paragraph{Effective field prescription (Section~5).}
\texttt{Hermite.rational\_descent} gives interpolation.
In \texttt{EffectiveAlg}, \texttt{scaled\_remainder} assumes a scaled
integral dividend and monic divisor, and \texttt{clear\_constant} and
\texttt{clear\_positive} clear remaining factors given integrality.
The open boxes, Minkowski argument and lattice rounding, exponent $8d-5$,
confluent determinant estimate and optimized discriminant bound are
proved in the manuscript.


\begin{thebibliography}{99}
\bibitem{light}
T.~Light, Uniform Tur\'an densities of single hypergraphs are
not well-ordered, \hexid{2612.10595v1}.
\end{thebibliography}
\end{document}